\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\subw}{\preccurlyeq}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\seg}{\operatorname{seg}}
\newcommand{\FPT}{\mathrm{FPT}}
\newcommand{\WH}{\mathrm{W}[1]}

\hypersetup{
 pdftitle={Finding centers and medians of strings at small edit distance},
 pdfauthor={Formal Phylogenetics},
 pdfsubject={Parameterized algorithms for consensus strings under Levenshtein distance},
 pdfkeywords={Center String, Median String, common supersequence, edit distance, Helly number}
}
\title[Centers and medians at small edit distance]{Finding centers and medians of strings\\
at small edit distance}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Gramm asked whether, on a fixed alphabet, one can find a string
within $r$ edits of every input string in fixed-parameter time
in $r$. We give such an algorithm for unit insertions, deletions
and substitutions, even when the alphabet is part of the input.
The exponent of input size is independent of $r$.

An insertion can shift a whole suffix, so a failed comparison
need not identify a wrong letter. We show when edits can move
by whole periods in a repetitive region without increasing the
distance to an input. We guess the local pattern of a shortest
edit sequence from one input to a solution. If this guess is
right, a failed comparison gives a short list of positions,
regions or letters containing a correct choice.

As an extension, we minimize the sum of the distances. Parameterized
by the maximum distance at an optimum, this problem is fixed-parameter
tractable on every fixed alphabet and $\mathrm{W}[1]$-hard on
unbounded alphabets.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
A collection of DNA sequences may contain thousands of bases per
sequence and differ at only a few places. Could all the sequences
have arisen from one word by at most $r$ edits each? Here a single
edit inserts, deletes or substitutes a letter. We write $d(S,T)$
for the least number of edits taking $S$ to $T$, the unit
Levenshtein distance.

For Hamming distance one can test a proposed answer position by
position. With insertions and deletions, a single edit can change
the positions of an entire suffix. Even two words can have many
possible centers. The words $(ab)^m$ and $(ab)^{m-1}$ have at
least $m$ different centers at radius one. Delete any one of
the $a$'s from the longer word. A further deletion of its partner
$b$ gives the shorter word.

In his 2003 dissertation Gramm \cite[\S5.3, Question~2, p.~84]{gramm}
asked for the parameterized complexity of Closest String with
edit distance on a fixed alphabet, with the distance bound as
parameter. The problem is also called \emph{Center String}.
Bulteau and Weller \cite[\S3.2.4]{survey} and Bulteau, Jones,
Niedermeier and Tantau \cite[\S4.1]{dag}, \cite[p.~6:10]{cpm}
asked about an algorithm parameterized by the radius alone.
Can the exponent of input size be made independent of $r$,
even when the number of strings is unbounded?

\subsection{The answer}
Yes. One can search for the edits of a center without specifying
all their positions in advance. A failed distance test tells us
where to try fixing some of this missing information.

Write $T_1,\ldots,T_n$ for a nonempty list of words over a
nonempty finite alphabet $\Sigma$. We allow empty words and count
repetitions separately. The alphabet can be part of the input.
Let $N$ denote the total encoded input size. A running time
$f(r)N^{O(1)}$ with computable $f$ means fixed-parameter
tractability in $r$.

\begin{mainanswer}\label{thm:main}
Given $T_1,\ldots,T_n$ and a nonnegative integer $r$, one can
find a word $X$ over $\Sigma$ such that
\[
                 \rad(X):=\max_i d(X,T_i)\le r
\]
or decide that none exists, deterministically in time
$(r+2)^{O(r)}N^{O(1)}$. One may prescribe the length of $X$.
\end{mainanswer}

Gramm defines Closest String with a common input and output
length \cite[p.~45]{gramm}. Taking this length in the theorem
answers his question. The unrestricted length version gives the
radius algorithm asked for in \cite{survey,cpm}. Neither
the number of words nor the alphabet size enters the parameter.
Trying successive radii starting at zero finds an optimal center
with the same form of bound in its optimum radius.

\subsection{Extensions}
The working group at Dagstuhl \cite[\S4.1, p.~146]{dag} asked how
far a result for common subsequences extends to insertions and
to general edits. Its parameter was the maximum number of deletions
from any one input. This suggests two questions about the center algorithm.
What happens if all edits must go in one direction? How much
depends on requiring every input to meet its bound?

\subsubsection{Insertions}
A common supersequence contains each input as a subsequence.
For a proposed length $L$ at least the longest input length, set
\[
       \Delta=L-\min_i |T_i|,\qquad \delta=L-\max_i |T_i|.
\]
The maximum insertion budget is $\Delta$. Starting with a
longest word leaves only $\delta$ insertions to find.

\begin{extension}\label{ext:insert}
Shortest Common Supersequence is fixed-parameter tractable in
$\Delta$. A search for a common supersequence of length at most
$L$ needs at most $\sum_{j=0}^{\delta}(\Delta+1)^j$ nodes with
polynomial work per node. In particular, the search is polynomial
for every fixed $\delta$.
\end{extension}

The center algorithm gives tractability by allowing individual
budgets and requiring equality in the length bound on distance.
The node bound comes from a direct rule for choosing an insertion.
Section~\ref{sec:insert} explains both arguments.

\subsubsection{Exceptions and small sublists}
Give row $i$ a nonnegative integer budget $b_i\le r$. A word
fails its test when $d(T_i,X)>b_i$. Let $t$ be a nonnegative
integer. If we allow $t$ failures, can we still reduce the
list of tests without losing information about any candidate?

\begin{extension}\label{ext:sample}
With individual budgets and optional prescribed length, deciding
whether a center exists with at most $t$ failures takes time $(2+r+t)^{O(r+1)}N^{O(1)}$. In time
$(2+r)^{O(r+1)}N^{O(1)}$ one can select a sublist of size at most
$(t+1)(r+2)^{O(r+1)}$ preserving, for every word $X$, the
number of failed tests truncated at $t+1$.

For every $r,t\ge0$, some list of $(t+1)2^{r+1}$ equal-length
binary words with budget $r$ has no such center of any length,
but every proper sublist has one of the common input length.
\end{extension}

Thus a linear dependence on $t+1$ is necessary even for preserving
feasibility alone. At $t=0$ the sublist defines precisely the same
intersection of edit balls. Section~\ref{sec:sample} proves
the bounds.

\subsubsection{Minimizing the sum}
The difference between requiring all the tests and counting how
many hold becomes important when $t$ is unrestricted. The same
difficulty occurs in the other full edit problem at Dagstuhl,
\emph{Median String}. A median minimizes
\[
                 P(X)=\sum_{i=1}^n d(T_i,X).
\]
The report leaves the parameter for this objective implicit. We
take the maximum distance to an input at a minimum-sum solution.
This choice lets us compare center and median at the same scale.
For any median $X$ and input diameter $D_0=\max_{i,j}d(T_i,T_j)$,
\begin{equation}\label{eq:diam}
                 D_0/2\le \rad(X)\le 2D_0.
\end{equation}
The first inequality follows from the triangle inequality. For
the second, $P(X)\le P(T_1)\le nD_0$, so some row is within
$D_0$ of $X$ and every row is within $2D_0$. This permits use
of a parameter computed from the input even when medians have
different radii.

\begin{extension}\label{ext:hard}
Over a growing alphabet, deciding whether the minimum sum is at
most a given threshold is $\WH$-hard in the input diameter,
equivalently in the radius of a median. This holds for distinct
words of a common length $m$ with diameter $m$, for which every
median has length and radius $m$. One may impose the additional
requirement that the threshold witness have radius at most $m$.

On the same lists, deciding whether some word passes at least a specified
number of tests of radius $m-1$ is $\WH$-hard in that radius.
\end{extension}

Here and below $\WH$-hardness rules out fixed-parameter
tractability under the usual assumption $\FPT\ne\WH$. The
reduction in Section~\ref{sec:hard} uses letters to name vertices
of a graph. A word of length $m$ can then describe a selection
from a graph of arbitrarily large order.

\subsubsection{Fixing the alphabet}
This obstruction disappears on a fixed alphabet, including the
usual nucleotide alphabet. A short edit script can still choose
among arbitrarily many positions. Section~\ref{sec:median} shows
how to restrict the positions that matter to the sum.

\begin{extension}\label{ext:median}
For $r=2D_0$ and $a=|\Sigma|$, one can find a median
deterministically in time
\[
                  (2+r+a)^{O((r+1)^4)}N^{O(1)}.
\]
Thus Median String is fixed-parameter tractable in the radius
of a median on every fixed alphabet.
\end{extension}

\subsection{Prior work}
Nicolas and Rivals \cite[Theorems~3 and~4]{nr} proved
$\WH$-hardness for Center String and Median String in the
\emph{number of inputs}, even over a binary alphabet.
Gramm \cite[p.~84]{gramm} infers hardness in the radius for
unbounded alphabets from the NP-completeness result of de la
Higuera and Casacuberta \cite{hc}. In the reduction attributed
to \cite{hc} by Nicolas and Rivals \cite[pp.~397--399]{nr},
adjoining the empty word to words of length $2s$ forces a
radius-$s$ center to be a common subsequence of length $s$.
Testing the $\binom{2s}{s}$ choices of positions in one original
word solves this case in fixed-parameter time in $s$ over any
alphabet. In \cite[Theorem~2]{nr} the target length $s$ itself
includes the longest input length. Neither argument establishes
hardness in the radius.

Maji and Izumi \cite{mi} list centers for equal-length inputs.
Their preprocessing bound is exponential in the number of words
even at fixed positive radius \cite[Theorem~3]{wtcs}.
Hoppenworth, Bentley, Gibney and Thankachan
\cite[p.~61:3]{esa} state that the problem is fixed-parameter
tractable in the edit radius. Of the works cited there,
\cite{bo,hufsky} concern Hamming distance and \cite{mi} gives
the listing algorithm just discussed. Our bound depends polynomially on
the number of words with an absolute exponent.

Bulteau, Jones, Niedermeier and Tantau \cite[Theorem~1 and
Corollary~2]{cpm} give an algorithm for Longest Common Subsequence
in the maximum deletion budget. Our length test
recovers the decision result. The insertion parameter
$\Delta$ differs from the excess $\delta$ over the longest input
discussed by Chen et al.\ \cite[\S\S4 and~5]{chen}. A single insertion
slot in their terminology may receive many letters. Here each
inserted letter costs one.

For Hamming distance, Boucher and Ma \cite[Results]{bm}
give fixed-parameter algorithms in the radius and number of
exceptions jointly. On growing alphabets they prove $\WH$-hardness
in the common length, radius and required number of successes
jointly. Alon, Jin and Sudakov \cite[Theorem~1.2]{ajs} showed
that any intersection of Hamming balls of radius $r$ in dimension
greater than $r$ is defined by at most $2^{r+1}$ of them. We
adapt the binary lower bound of Raman, Subedi and Tewari
\cite[Lemma~22]{rst} by separating bits with long constant
words. Our upper bound applies disjointness representation
\cite[Definition~3.1]{rep} to sets of edit data.

For Median String, the threshold in Bulteau and Weller
\cite[\S3.2.4]{survey} bounds the \emph{sum} of the distances.
A small maximum distance allows a large sum. For instance, a
list of $k$ copies each of $a$ and $b$ has optimum sum $k$
and diameter one. Theorem~\ref{ext:hard} gives hardness in diameter
and even in maximum input length.

\subsection{Proof strategy}
Fix one input as an anchor. A center is specified by at most
$r$ changes to that word. Guess the kinds of changes and some
bounded information about their spacing. For each realizable
guess, a path through a layered graph produces a trial word. A row
that rejects this trial guides the next guess.

Suppose that a shortest script from the anchor to a solution
has the guessed description. Its edits may be far from those
of the trial.
In regions with no short period, two sufficiently long copies
in a low-cost alignment must agree on their anchor coordinates.
Inside a periodic region one can instead cut the alignment at
period boundaries. These cuts let us compare a solution with
the trial while moving whole groups of edits. If the trial
loses a comparison that the solution wins, the row must expose
a specific difference between their edits. Branching on those
differences takes only a bounded number of steps.

The same comparison works with the roles of row and center
exchanged, which gives the small sublist. For medians, improving
one comparison may offset losses on many others. We first use
optimality to locate the parts of the anchor in which a median
can differ. To find the positions within periodic parts we replace
the changed pieces by powers of the period word. A weighted
comparison with these auxiliary words singles out rows on which
the positions can matter. Some correct position occurs frequently
among those rows, unless the choice of positions is immaterial.

\section{Proof of the main theorem}\label{sec:main}

A center lies within $r$ edits of the first input $W$. Trying all
ways to make these edits takes a power of $|W|$ that grows with
$r$. We divide the choices into a bounded description, called a
\emph{profile}, and a set of exact data, called \emph{keys}.
A comparison with a failed row will tell us which keys to try.

\subsection{Alignments and edit scripts}
Number letters from zero, and write $W[i,j)$ for the letters
in positions $i$ through $j-1$. An alignment reads both words in
order. A column pairs two letters or pairs one letter with a gap.
Equal letters cost zero and all other columns cost one.

\begin{lemma}\label{lem:distance}
The distance $d$ is the minimum alignment cost. It is symmetric,
satisfies the triangle inequality and obeys
\[
 \bigl||S|-|T|\bigr|\le d(S,T)\le\max\{|S|,|T|\},\qquad
 d(SU,TV)\le d(S,T)+d(U,V).
\]
The lower bound is attained exactly when a shorter word is a
subsequence of the longer, with equality of words for equal lengths.
Applying the same letter map to both words cannot increase distance.
\end{lemma}

\begin{proof}
An alignment gives an edit sequence. To compose alignments through
a shared word, synchronize the columns reading each of its letters,
inserting gaps for columns that skip that word. Project to the outer
words and omit any double gaps. The cost per column is at most
the sum of the costs before projection, by the discrete metric
on letters and a gap. This proves the triangle inequality for the
minimum cost, so composing single edits proves the reverse bound
on distance. Reverse the roles for symmetry and concatenate
alignments for the second inequality. Pair as far as possible for
the upper length bound. For the lower bound, equality allows
only matches and gaps in one direction. A letter map preserves
every match.
\end{proof}

A script acts on $W$ from left to right. It lists \emph{events}
at coordinates $i$ equal to the number of anchor letters already
consumed. An event can read the next letter, emit a letter or
do both. Thus its description consists of $i$, a read bit and
an optional output letter. If both actions occur we allow the
output to equal the letter read. An event that reads ends at
$i+1$ and an insertion ends at $i$. Each event starts at or
after the end of its predecessor and ends by $|W|$. In particular
one can insert repeatedly at the same coordinate and at the very
end. A script satisfying these rules is legal. Copy the anchor
between events and after the last event. Write $W[s]$ for the
result of script $s$ and $\#s$ for its number of events.

\begin{lemma}\label{lem:script}
A legal script has $d(W,W[s])\le\#s$. Its output length is $|W|$
plus the number of emissions minus the number of reads by events.
Every word $S$ has a script of length $d(W,S)$, called a shortest
script. Removing $k$ events preserves legality and changes the
output by distance at most $k$. Every sublist of a shortest script
is shortest to its own output.
\end{lemma}

\begin{proof}
Use one alignment column per event and exact matches for the
intervening copies. Conversely, record only the paid columns of
an optimal alignment. Removing an event leaves all other coordinates
legal. It restores a read letter and removes an emission, when
present, replacing one by the other in a single substitution if
both occur. Repeat for the $k$ events. A cheaper path to the
sublist output followed by these changes in reverse would beat the
original shortest script.
\end{proof}

One may split the anchor at any cut where no event straddles
the cut, assigning insertions there consistently with their order.
The outputs of the consecutive pieces concatenate to the original
output. A prefix so obtained ends within $\#s$ letters of its
anchor coordinate. If $s$ is shortest, the distance from each
piece of the anchor to its corresponding output is the number of
events assigned to the piece. A strict saving on a piece would
reduce the whole cost by concatenation.

\subsection{What to record about an edit}
Use the following integer scales throughout this section.
\begin{equation}\label{eq:scales}
 D=4r+1,\qquad B=10D,\qquad G=20D,\qquad H=100D^2.
\end{equation}
Here $D$ bounds the displacement in an alignment through the
anchor, $G$ counts segments, and $H$ counts letters. A positive
integer $p$ is a period of a word when letters $p$ positions
apart agree wherever both occur.

\begin{lemma}\label{lem:partition}
One can partition $W$ into consecutive segments so that
each nonfinal segment has length at least $B$, every segment
longer than $B$ has a period at most $D$, and the union of two
adjacent segments has no period at most $D$.
\end{lemma}

\begin{proof}
At each step take the longest remaining prefix with a period at
most $D$, extending it to length $B$ if shorter and enough letters
remain, or taking the remainder if fewer than $B$ letters remain.
If two adjacent segments had such a period together, the first
could have extended through the second. Stop at the end of $W$.
For the empty word take one empty segment.
\end{proof}

Assign coordinate $i$ to the segment containing the letter at $i$.
Assign $|W|$ to the final segment. Write $\seg(i)$ for its segment
index. In a segment $[a,b)$ use the least period $p\le D$ if one
exists, and set $p=0$ otherwise. The empty segment has $p=1$.
On a nonempty segment with $p>0$ the letters are given
by repeating the first $p$ letters $U$ and stopping at $b$.
Indeed one can subtract $p$ from an offset repeatedly. A
\emph{period boundary} is a cut at $a+jp$ in $[a,b]$.

The profile of a script records a label for each event in order.
It records the read and emission bits and the following integers,
each truncated above at $R-1$, where $R=R(r)=6H+4G+2D+3$.
\begin{enumerate}
\item Record $i-a$, $b-i$, $p$ and the phase $(i-a)\bmod p$.
For $p=0$ use $i-a$ for the phase.
\item For an emitted letter $c$, record the first $u$ in
$0,\ldots,2D$ such that $i+u-D$ is a valid position of $W$
carrying $c$. Use $2D+1$ if none exists or there is no emission.
\item Record the increments in segment index and in anchor
coordinate from the preceding event, both zero at the first event.
\end{enumerate}
The profile omits the absolute position and the identity of a
letter absent from the window. To request exact information, tag
events by their indices $0,1,\ldots$ in the list. Each event
contributes keys giving its segment index, its coordinate and,
if present, its emitted letter, each with the tag and the kind
of data. Denote this set by $K(s)$.

\begin{lemma}\label{lem:profile}
At most $(1+4R^7)^r$ profiles of length at most $r$ need be tried.
All realizations of one profile have equal output length.
Given a profile and a set $J$ of prescribed keys, one can find
a legal realization $s$ with $J\subseteq K(s)$, or certify
nonexistence, in polynomial time in the explicit data.
\end{lemma}

\begin{proof}
The labels come from a set of size $4R^7$. Pad shorter lists
with a separate marker. The bits determine the length by
Lemma~\ref{lem:script}. For each tag make a layer of all possible
events on $W$ over $\Sigma$. Reject a key with no such tag.
Keep vertices satisfying the unary label fields and all required
keys at that tag. Join successive vertices exactly when their
order is legal and their increments give the prescribed fields.
At the first vertex check zero increments. Paths through the
layers correspond precisely to realizations. There are at most
$2(|W|+1)(|\Sigma|+1)$ vertices per layer, and reachability
with predecessors produces a path. The empty profile realizes
exactly the empty script.
\end{proof}

For a row script $z$, define the set $Q(z)$ of keys that the
row can detect. For each event of $z$ at coordinate $j$ include,
with \emph{every} tag from $0$ to $r-1$, all nonnegative segment
indices within $2G$ of $\seg(j)$, coordinates within $4H$ of $j$,
and its emitted letter if present. Keep the kinds of keys distinct.

\begin{lemma}\label{lem:keys}
If $\#s\le r$ and $\#z\le 2r$, then
\[
       |K(s)|\le 3r,\qquad
       |Q(z)|\le q(r):=2r^2(4G+8H+3).
\]
\end{lemma}
\begin{proof}
Each event of $z$ contributes at most $4G+1$ segment indices,
$8H+1$ coordinates and one symbol for each of $r$ tags.
\end{proof}

\subsection{How a failed comparison guides the search}
The following implication is the main geometric fact. Its
direction matters. The source is a shortest script to a
hypothetical answer. The trial can be any realization produced
by the layered graph.

\begin{proposition}\label{prop:transfer}
Let $s$ be shortest with $\#s\le r$, and let $s'$ be legal
with the same profile. Let $T=W[z]$ for a legal $z$ with
$\#z\le 2r$.
If $d(W[s],T)\le r$, then
\begin{equation}\label{eq:transfer}
 K(s)\cap Q(z)\subseteq K(s')
 \quad\Longrightarrow\quad
 d(W[s'],T)\le d(W[s],T).
\end{equation}
\end{proposition}

Before proving the proposition, consider how to use it.
Allow any budgets $b_i\le r$. Choose $W=T_1$. For each profile
start with $J=\varnothing$. Try a realization $s'$ as in
Lemma~\ref{lem:profile}. Stop this branch if none exists or its
output has the wrong length. Test the trial against the rows.
If it passes, return it. Otherwise choose a failed row $T_i$
and a shortest script $z_i$ from $W$ to it. For a script longer
than $2r$ use only its first $2r$ events in forming the query.
For each key in
\[
                         Q(z_i)\setminus K(s')
\]
recur with that key added to $J$. Test nodes down to depth $3r$.

\begin{lemma}\label{lem:search}
Assuming Proposition~\ref{prop:transfer}, the search succeeds
whenever a feasible word exists. For each profile the search
visits at most $(1+q(r))^{3r}$ nodes.
\end{lemma}

\begin{proof}
Let $S$ be feasible and choose a shortest script $s$ to $S$
from $W$. Since $S$ satisfies the anchor, $\#s\le r$. Follow
its profile. As long as $J\subseteq K(s)$ a realization exists
and the length test passes. The chosen failed row is at distance
at most $2r$ from $W$ via $S$, so its entire script is used.
If every key of $K(s)$ in $Q(z_i)$ belonged to $K(s')$,
\eqref{eq:transfer} would make the trial pass the test as well.
Thus a branch adds a key of $K(s)$, necessarily a new one
because $J\subseteq K(s')$. At most $3r$ such additions are
possible. With at most $q$ children per node, a tree of depth
$h$ has at most $(1+q)^h$ nodes by induction on $h$.
\end{proof}

\subsection{Cuts in an alignment}
To prove Proposition~\ref{prop:transfer}, we need to locate
unchanged stretches of the anchor on the two sides of a comparison.
Throughout, the current source word $S$ comes from a script of
at most $r$ events, the row $T$ from at most $2r$ events, and
we compare $S$ with $T$ at cost at most $r$.

Along that comparison choose a cut after each $i$ letters of $S$,
using the same choice whenever we revisit that index. For instance
one may include all insertions at that cut. Let $f(i)$ be the number
of letters of $T$ consumed and $u(i)$ the cost spent. Both are
nondecreasing and $|f(i)-i|\le r$ by the prefix length bound.
Between cuts $i\le j$ the two slices have distance at most
$u(j)-u(i)$. The prefix before the first cut and suffix after
the last include any outstanding end columns. We may also cut at
the very beginning or end of the comparison.

\begin{lemma}\label{lem:quiet}
Suppose $S$ copies one uninterrupted stretch of the anchor.
Divide it into $r+1$ consecutive test intervals. Suppose $T$
copies the same stretch without interruption, with at least
$D$ more anchor letters on either side. In some
interval the comparison matches every letter to an equal anchor
letter, at a constant shift of magnitude less than $D$. The
same shift relates all the chosen cuts of that interval, including
its endpoints.
\end{lemma}

\begin{proof}
Use the designated copies of the intervals in $S$. The costs
between their successive endpoint cuts sum to at most $r$.
On an interval of zero cost every column is a match and $f(i)-i$
is constant. The anchor and source positions differ by at most
$r$. The displacement of the comparison is at most $r$, and that
of the indicated copy in $T$ is at most $2r$. More precisely,
extend the translation taking that copy in $T$ back to the anchor
to all coordinates. The composed shift on the interval is at most
$r+r+2r<D$ in magnitude. The margins therefore place the whole
matched interval inside the indicated copy.
\end{proof}

\begin{lemma}\label{lem:cuts}
The following cuts can be found in any such comparison.
\begin{enumerate}
\item If $S$ and $T$ both copy the same $G$ consecutive segments,
some cut there has identical anchor coordinates on the two sides.
\item Within a segment $[a,b)$ of least period $p\le D$, suppose
$S$ copies an interval of length $H$ and $T$ copies that interval
with $D$ additional letters on either side, all in $[a,b)$.
Some cut in the interval on the source side lands on a period
boundary on each side. Its anchor coordinates differ by less
than $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first claim skip the first segment and take $r+1$
consecutive disjoint pairs of segments as test intervals.
There are at least two segments left over since
$1+2(r+1)+2\le G$. Each end thus has a spare nonfinal segment
of length at least $B$. By Lemma~\ref{lem:quiet}, some pair
matches a translate with shift $e$, $|e|<D$. If $e>0$, letters
of the pair at distance $e$ agree by comparison with the
translate. For $e<0$ compare the later letter to its translate.
Either would give the pair period $|e|$, contrary to
Lemma~\ref{lem:partition}. Hence $e=0$.

For the second claim take $r+1$ successive intervals of length
$3D$ inside the $H$ letters, possible since $3D(r+1)\le H$.
In the exactly matched interval advance to the next period
boundary on the source, advancing zero if already there. This
takes fewer than $p$ steps and leaves a whole copy of $U$.
The row sees the same word. No nontrivial rotation of $U$ can
equal $U$, since such a rotation through $j$ places would make
$j$, $0<j<p$, a period of the whole segment. Thus the other
cut is a period boundary as well.
\end{proof}

\subsection{Recovering the cost of isolated events}
First consider edits that are far from any change in the row.
Here separation is measured in whole segments.

\begin{lemma}\label{lem:erase}
Let $s$ be a shortest script to $S$ and $M$ a nonempty
consecutive part with first and last segment indices $a,b$.
Suppose all other events of $s$ and all events of $z$ have
segment indices outside $[a-G,b+G]$. Delete $M$ from $s$
to obtain a word $S_0$. Then
\[
                 d(S_0,T)+\#M\le d(S,T).
\]
\end{lemma}

\begin{proof}
Take an optimal comparison. The row copies the anchor from
segment $a-G$ through segment $b+G$, clipping this range
at the ends of the word. The source copies the exterior
segments of this range. On each side with $G$ exterior
segments use the first part of Lemma~\ref{lem:cuts} to cut
at a common anchor coordinate. If fewer are available,
cut at the word boundary on both sides. The hypotheses in
this case exclude all earlier events on the left or all later
events on the right, including insertions at the end.

Between these cuts $T$ is the unchanged anchor slice. The
corresponding part of $S$ is the output of $M$ on that slice.
It has distance exactly $\#M$ from the slice by shortestness.
Replacing it by the slice gives $S_0$ and saves the cost of
the middle comparison. The cuts use the specified occurrences
of the copies, so a repeated word elsewhere has no effect.
\end{proof}

Pair the events of $s,s'$ by tag and assume the key inclusion
in \eqref{eq:transfer}. A source event within $2G$ segments of
a row event has the same segment index as its partner. A source
event within $4H$ letters of a row event has the same coordinate
as its partner. Any letter emitted by both the source event and
some row event must be emitted by the partner. These facts use
the kind and tag of the key.

For any two paired events in order, the segment gaps on the two
sides agree if either is at most $4G$. The coordinate gaps agree
if either is at most $6H$. Indeed the consecutive gaps are
nonnegative and agree after truncation at $R-1$, larger than
both thresholds. A sum below the truncation level determines
each summand without truncation. Consequently the gap facts
remain true on paired sublists.

Group successive events of $s$ whenever their segment indices
differ by at most $4G$, taking maximal groups. On a group,
the difference between partner and source segment indices is
constant. If it is nonzero, no row event is within $2G$ segments
of any member. Every segment between the extreme indices is
within $2G$ of a member, as are the exterior $G$ segments on
each side. Other groups are separated by more than $4G$.
Lemma~\ref{lem:erase} therefore applies.

Delete each such group from both scripts. On the source side
shortestness persists by Lemma~\ref{lem:script}, and deleting
$k$ events in total saves at least $k$ on the row. Keep the
original pairing on the remaining events. Their segment indices
agree. We next change the emitted letters and then the positions
of these events.

\subsection{Changing the letters}
If the coordinates of partners in one segment differ, both
are more than $3H$ from either end of that segment. Indeed
any shorter margin would be recorded exactly and force the
coordinates to agree. Such a segment is longer than $B$,
so it has a positive period $p\le D$ and the phases agree
without truncation. The windows of radius $D$ at the two
coordinates consequently agree letter for letter. When
coordinates are equal even a truncated window is identical.

\begin{lemma}\label{lem:letters}
Changing the surviving source emissions to their partners'
letters, without changing coordinates, cannot increase the
distance to $T$.
\end{lemma}
\begin{proof}
Consider one change at coordinate $i$ in an optimal comparison
of the current source with $T$. The flags agree, so only a
column of cost zero at the emitted letter could cause trouble.
If the matched row letter came from an event, the letter key
already forces agreement. If it was copied, its anchor coordinate
differs from $i$ by at most $r+r+2r<D$, by the displacements of
the two scripts and the comparison. Thus the recorded window
offset for the source letter is not the sentinel. The partner's
equal field points to the same letter in an identical window.
In either case a match survives. A deletion or a paid pair
still costs at most one. The new comparison therefore costs at
most the old one, and the argument can be repeated.
\end{proof}

\subsection{Moving edits through a periodic segment}
The next lemma explains how to move a change even if the
comparison meets other edits near its destination. We call the
interval enclosing the change a \emph{box}.

\begin{lemma}\label{lem:box}
In a segment of least period $p\le D$ with period word $U$,
take a box $[i,j)$ with endpoints at period boundaries. Assume
$j-i\ge 2H$ and the segment contains $[i-D,j+D)$.
The source script copies the first and last $H$ letters of
the box, with all its events in the box between these margins.
Let $S=LAR$, where $A$ is the resulting output of the box.
Suppose the row script has no event in $[i-D,j+D)$.

In any comparison of cost at most $r$ there are cuts at the
designated occurrence of $A$ giving
\[
               A=U^h F U^k,\qquad
               F\ \text{compared with}\ U^v
\]
for nonnegative integers $h,k,v$. In an optimal comparison,
$c=h+v+k$ satisfies
\begin{equation}\label{eq:charge}
               d(LU^cR,T)+d(A,U^c)\le d(S,T).
\end{equation}
\end{lemma}

\begin{proof}
The row copies $[i-D,j+D)$ since any event to its left reads
at most one letter. Apply the second part of Lemma~\ref{lem:cuts}
in each source margin, using the same comparison. The source cuts
are ordered. Their images are ordered within the same copy in
the row, so the slice of the row between them is $U^v$.
The parts of $A$ outside the cuts are $U^h$ and $U^k$.
In particular the cut indices in $S$ are $|L|+hp$ and
$|L|+|A|-kp$.

Replacing $F$ by $U^v$ saves at least $d(F,U^v)$ by keeping
the outer comparisons and matching the inserted piece exactly.
Since $d(A,U^c)\le d(F,U^v)$ by adjoining the same flanks,
this proves \eqref{eq:charge}.
\end{proof}

\begin{lemma}\label{lem:move}
Under the hypotheses of Lemma~\ref{lem:box}, translate the
events of the box together with the box itself by a multiple
of $p$ within the segment, leaving at least $D$ letters on either side
of the translated box in that segment. Suppose the preceding script ends
by both left endpoints and the following script starts at or
after both right endpoints. The distance to $T$ cannot increase.
\end{lemma}

\begin{proof}
The translated box reads the same anchor letters and receives
the same edits at the same relative positions, hence writes
the same $A$. In either placement replace $A$ by the power
$U^c$ from \eqref{eq:charge}. This produces the same intermediate
word. Indeed, if the left endpoints differ by $ep$, the slice
between them and the slice between the right endpoints are
both $U^e$. The equality is
\[
                          U^eU^c=U^cU^e.
\]
It holds even when the boxes overlap. In the new placement
one can replace $U^c$ by $A$ at cost at most $d(A,U^c)$.
The triangle inequality through this intermediate word and
\eqref{eq:charge} prove the claim. The row needed to be free
of edits only near the original box.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
After the group deletions and Lemma~\ref{lem:letters}, only
coordinates remain to be changed. Form maximal consecutive
blocks by joining successive surviving events at coordinate
gaps at most $6H$. The gap facts give the same blocks in the
target and a common translation on each block.

Consider a moving block. Every event of the block in either
placement is more than $3H$ from its segment ends. Neighbors
at distance at most $6H$ therefore cannot straddle a boundary.
The block lies in one segment, and phase agreement makes the
translation a multiple of its period. Let $s_0,s_1$ be the
first and last source coordinates of the block. There is no
row event in $[s_0-3H,s_1+3H]$. Such an event would be within
$3H$ of a block member, whose coordinate key would then prevent
it from moving.

Round $s_0-2H$ down and $s_1+2H$ up to period boundaries $i,j$.
The rounding changes either endpoint by less than $p\le D$.
Since $2D<H$, the $D$-neighborhood of this box lies within
the segment and the cleared interval. The block leaves both
$H$-letter margins unchanged. Rounding the destination gives
exactly the translate of the box.

It remains to keep the other events outside both boxes during
the move. Take the blocks in order, moving the leftward blocks
from left to right, and then the rightward blocks from right
to left. To see why this order works, write $[a_\ell,b_\ell]$
and $[a'_\ell,b'_\ell]$ for the source and target spans.
Successive spans have a gap greater than $6H$ in both lists.
In the first sweep the preceding blocks are at the earlier
of their two positions. Their right endpoints are therefore
at most the corresponding target endpoints. The following
blocks are still at their source positions. In the second sweep
the preceding blocks have right endpoints at most their source
endpoints and the following blocks are at their target positions.
In either sweep all other events stay more than $6H$ from
both placements on the appropriate side. The box extends less
than $3H$ beyond the span, and an event reads at most one
letter. This gives the separation required by Lemma~\ref{lem:move}.

All intermediate scripts still have at most $r$ events and
the comparison cost has stayed at most $r$. We have reached
the target subscript. Restoring its $k$ deleted events costs
at most $k$ by Lemma~\ref{lem:script}, covered by the saving
on the source side. This proves \eqref{eq:transfer}.
\end{proof}

\subsection{Running time}
\begin{proof}[Proof of the main theorem]
An accepted trial meets all the tests. Conversely,
Proposition~\ref{prop:transfer} and Lemma~\ref{lem:search}
give a successful branch for any feasible instance. This
argument works for individual budgets $b_i\le r$. Witnesses
can be sought over just the observed letters, or one arbitrary
letter of $\Sigma$ if all inputs are empty. Mapping every other
symbol to one of these letters preserves length, fixes the inputs
and cannot increase any distance. Thus the layered search can
use an alphabet of size at most $N+1$.

The number of nodes, including the choice of profile, is at most
\begin{equation}\label{eq:nodes}
               (1+4R^7)^r(1+q(r))^{3r}.
\end{equation}
The partition can be computed by testing periods and extending
prefixes. A shortest alignment is found by the usual table of
prefix distances, taking the minimum over the possible last
columns and retaining a minimizing predecessor. Thus all work per
node, including Lemma~\ref{lem:profile}, is polynomial in $N+r$.
Both $R$ and $q(r)$ are polynomial in $r$, giving the stated
time. When $r=0$ the empty script suffices to test equality.
\end{proof}

\section{A bound on insertions}\label{sec:insert}
The length constraint in the center problem can force every paid
column to be an insertion. We first use this observation to
compare insertion and deletion budgets. We then give a direct
search whose depth is the \emph{smallest} insertion budget.

\subsection{Testing one direction of edits}
\begin{lemma}\label{lem:cap}
If all input lengths are at most $L$, a common supersequence
of length at most $L$ exists exactly when the center test at
length $L$ succeeds with $b_i=L-|T_i|$. If all lengths are at
least $L$, a common subsequence of length at least $L$ exists
exactly when the length-$L$ test succeeds with $b_i=|T_i|-L$.
\end{lemma}
\begin{proof}
Pad a supersequence with any letter of $\Sigma$, or truncate a
subsequence, to reach length $L$. In either direction the test
at that length requires equality in the lower bound of
Lemma~\ref{lem:distance}. This is exactly the required subsequence
relation.
\end{proof}

Taking $r=\max_i b_i$ in Section~\ref{sec:main} gives the
fixed-parameter algorithms in the respective maximum budgets.
We write $W\subw X$ when $W$ is a subsequence of $X$.

\subsection{Choosing an insertion}
Suppose $W$ is the current word, $|W|<L$, and some input
$T$ of length at most $L$ is missing, meaning $T\not\subw W$.
Scan $W,T$ from the
left, advancing both when the heads agree. On a disagreement
offer the child obtained by inserting the current head of $T$
just before the head of $W$. Then advance only in $W$ and
count one skip. At the start of each step, stop if the number
of skips exceeds $L-|T|$ or if $T$ has ended. Otherwise, if
$W$ has ended, offer the child obtained by appending the current
head of $T$ and stop.
Each offer inserts a letter in the original $W$ of this node.

\begin{lemma}\label{lem:insert}
At most $L-|T|+1$ children are offered. If $W,T\subw X$
and $|X|\le L$, one of these children is a subsequence of $X$.
\end{lemma}
\begin{proof}
An offer occurs at most once per skip count. Read $X$ and
advance the greedy embeddings of both $W$ and $T$ in it,
ignoring letters that advance neither. Some position advances
only $T$, since otherwise its embedding would be contained in
that of $W$. Until the first such position, equal heads
advance together and a disagreement advances only $W$. Thus
the scan reaches the corresponding prefixes. There have been
at most $|X|-|T|$ skips, since each uses a position outside
the embedding of $T$. The offer at this point uses the
position that advances only $T$, leaving the entire embedding
of $W$ intact.
\end{proof}

For example, if $W=a^q$, $T=b$ and $L=q+1$, every placement
of $b$ gives a possible $X$. Each such $X$ contains just one
of the offered words, since they all have the same length.

\begin{proof}[Proof of Theorem~\ref{ext:insert}]
Start at a longest input. Return the current word if it
contains every input. Otherwise reject this branch at length
$L$, and at a shorter word branch on the offers for any missing
input. By Lemma~\ref{lem:insert}, a feasible witness extending
the current word extends some child, which proves completeness
by induction on the remaining length. Each step adds one
letter, so there are at most $\delta$ steps. The branching
factor is at most $\Delta+1$, giving the stated bound.

If $L$ covers the concatenation of the inputs, simply return
that concatenation. Otherwise $L$ is bounded by their total
length. Subsequence checks and the scan take $O(n(L+1))$
symbol operations per node, charging the cost of copying a
child to the child. Depth-first search can generate siblings
on demand and uses polynomial space. Increasing $L$ from the
longest input length up to the first success gives an optimum
in fixed-parameter time in its maximum insertion budget.
\end{proof}

\begin{corollary}\label{cor:insert}
If no common supersequence has length at most $L$, where $L$
is at least the longest input length, the same holds for some
sublist of size at most $1+\sum_{j=0}^{\delta}(\Delta+1)^j$.
\end{corollary}
\begin{proof}
Retain the anchor and one missing input used at each failed
node, including terminal nodes. Any solution to these tests
would extend the anchor and hence a path by Lemma~\ref{lem:insert}.
At a terminal node of length $L$ it would have to equal a word
missing a retained input.
\end{proof}

\section{Exceptions and intersections of edit balls}\label{sec:sample}
A failed distance test can be ignored when exceptions are allowed.
We show how to extract useful information despite this choice.
We then turn the comparison around, using profiles of the
\emph{input} words to preserve the tests for all candidates
simultaneously.

\subsection{Allowing failed tests}
\begin{proposition}\label{prop:outliers}
If $t<n$, one can search for a center with at most $t$
failed tests using at most
\begin{equation}\label{eq:outnodes}
             (t+1)(1+4R^7)^r\bigl(1+(t+1)q(r)\bigr)^{3r}
\end{equation}
nodes with polynomial work per node in $N+r$.
\end{proposition}
\begin{proof}
Try each of any $t+1$ occurrences as anchor. Some tried anchor
is within $r$ of a feasible word $S$ if one exists. At a trial
with more than $t$ failures, choose any $t+1$ failed rows.
Use the union of their queries, with the same script truncation
as in Lemma~\ref{lem:search}. At least one of these rows accepts
$S$. On that row the argument of the lemma produces a new key of
the shortest script to $S$, so branching on the union suffices.
The depth stays $3r$ and the branching factor is at most
$(t+1)q(r)$. This gives \eqref{eq:outnodes}.
\end{proof}

If $t\ge n$, no test restricts the output. Under a prescribed
length given in binary one can decide feasibility immediately
and specify an arbitrary repetition of that length. Writing
out such a word explicitly takes additional time proportional
to its length.

\subsection{Keeping representatives}
The following elementary form of disjointness representation
suffices. It allows repeated sets and unequal sizes.

\begin{lemma}\label{lem:reps}
For a finite indexed family of sets $K_i$, each of size at most
$b$, one can keep at most $(1+bd)^b$ indices so that for every
set $Q$ of size at most $d$, if some $K_i$ avoids $Q$, a
retained set avoids it. The construction takes
$(2+b+d)^{O(b+1)}$ times a polynomial in the input size.
\end{lemma}
\begin{proof}
Return the empty list for an empty family. If some $K_i$ is
empty, keep just that index. Otherwise $b\ge1$. Greedily
select pairwise disjoint sets, stopping at $d+1$ or when none
can be added. In the former case keep those indices. Each
member of $Q$ can hit at most one selected set.

In the latter case the union $U$ of the selected sets has
size at most $bd$ and intersects every set, by maximality and
nonemptiness. For each $a\in U$ recurse on the indices containing
$a$, removing $a$ from their sets. Return the union of the
selected indices from these calls. If $K_i$ avoids $Q$, take
$a\in K_i\cap U$. The corresponding call gives an avoiding
set, and restoring $a$ preserves avoidance since $a\notin Q$.
The size bound follows from $d+1\le(1+bd)^b$ and
\[
                 bd(1+(b-1)d)^{b-1}\le(1+bd)^b .
\]
The recursion has depth at most $b$ and at most $bd$ children
per node.
\end{proof}

\begin{proposition}\label{prop:sample}
Put
\[
 C_r=2+(r+1)(1+4R(2r)^7)^{2r}(1+6r q(2r))^{6r}.
\]
For any finite list of constraints with budgets at most $r$,
a sublist of size at most $C_r$ has the same set of words
passing all tests.
\end{proposition}
\begin{proof}
For a nonempty list retain one anchor $W$. If a row lies
farther than $2r$ from $W$, keep that row too and stop.
No word passes both tests. Otherwise fix a shortest script
$s_i$ to each row $T_i$ from $W$ and form profiles and keys
at parameter $2r$. Group the rows by budget and profile. The
number of groups is at most $(r+1)(1+4R(2r)^7)^{2r}$.
In each group apply Lemma~\ref{lem:reps} to $K(s_i)$ with
$b=6r$ and $d=q(2r)$, keeping these representatives in
addition to the anchor. This gives the size bound.

If $X$ passes the retained tests, then $d(W,X)\le r$. Take
a shortest script $z$ to $X$ and form $Q(z)$ at parameter
$2r$. To check an arbitrary row $T_i$, use the query
$Q(z)\setminus K(s_i)$ in its group. Since $K(s_i)$ avoids
this query, there is a retained $T_j$ in the group with
\[
                        K(s_j)\cap Q(z)\subseteq K(s_i).
\]
Apply Proposition~\ref{prop:transfer} with $s_j$ as source,
$s_i$ as trial, and $X$ in the role of the comparison row.
It gives $d(T_i,X)\le d(T_j,X)\le b_j=b_i$. Even letters of
$X$ outside the input alphabet are allowed here, by adjoining
them for the comparison. This proves the assertion, which is
immediate for the empty list.
\end{proof}

\subsection{Repeated selection and a lower bound}
\begin{proof}[Proof of Theorem~\ref{ext:sample}]
Proposition~\ref{prop:outliers} gives the search bound.
Apply Proposition~\ref{prop:sample} to the remaining rows
for $t+1$ rounds or until none remain, removing each sample
and keeping their union. If an omitted test fails on $X$,
it was present in every round. Each sample must therefore
contain a failure on $X$. The samples are disjoint, so at
least $t+1$ retained tests fail. Otherwise every failure is
retained. This proves the truncated count identity with at
most $(t+1)C_r$ tests. Each nonempty round removes at least
one row. Lemma~\ref{lem:reps} gives the claimed construction
time since $q(2r)$ is polynomial in $r$.

For the lower bound, encode a vector in $\{0,1\}^{r+1}$ by
replacing each bit $b$ by the block $0^{2r}b0^{2r}$. Take
$t+1$ copies of each encoded vector. For an arbitrary candidate
$X$ choose a vector as follows. For each block with midpoint
coordinate $i$ look in $X$ at positions from $i-r$ to $i+r$,
ignoring positions outside $X$. Choose bit zero if a one occurs
there, and bit one otherwise.

Suppose the chosen word were within $r$ edits of $X$. In an
alignment to $X$ some entire block would be copied at zero cost,
by taking successive cuts at block boundaries as in
Lemma~\ref{lem:quiet}. Its midpoint lands within $r$ of $i$.
Thus the inspected window lies inside the copied block and
contains its midpoint. The bit is one exactly when the window
contains a one, contradicting its choice. Hence $X$ fails on
all $t+1$ copies.

If any occurrence is omitted, encode the complement of its vector.
Every different vector agrees with that complement in some
coordinate, so at most $r$ midpoint substitutions suffice for
each such row. Only the remaining copies of the omitted vector
can fail. This gives a center of the common input length for
every proper sublist.
\end{proof}

\section{When the alphabet can grow}\label{sec:hard}

A distance test can encode the requirement that a pair of chosen
vertices be adjacent. The device is a shift by one position.
Matching a single shifted letter pays only for the shift. Matching
both shifted letters saves one unit. We use the same saving to
count satisfied rows and to price a median.

\subsection{Words for a graph}
Consider a simple undirected graph on a nonempty vertex set $V$
and a target clique size $2\le k\le |V|$. Put $m=k+1$. Each
pair $(i,v)$, $0\le i<m$, $v\in V$, is a letter called a code.
All rows have length $m$. Each has a private filler, distinct
from the codes and from all other fillers, used at every
unspecified position in the row.

\begin{enumerate}
\item For each $0\le i<j<k$ and each ordered adjacent pair
$(u,v)$ make an \emph{edge row}. Put $(i,u)$ and $(j,v)$
in positions $i+1$ and $j+1$. Use both orientations of each
edge. Let $E$ be the number of edge rows.
\item Put $b=m(E+1)+1$. For every code $(i,v)$ make $b$
\emph{vote rows}, each with that code in position $i$.
\item Make $(m+1)(b+E+1)+1$ \emph{neutral rows}, each filled
entirely with its own private letter.
\end{enumerate}

Let $n$ be the total number of rows. They are distinct since
$m\ge3$ and each row contains its filler. The input diameter
is $m$, attained by any two neutral rows. The construction
is polynomial since $E\le k^2|V|^2$ and letters can be numbered
consecutively. Define
\[
                    K=mb+\binom{k}{2}.
\]
There are at least $mb$ vote rows and more than $m^2$ neutral
rows, so $K\le n$.

\begin{lemma}\label{lem:matching}
For a word of length $\ell$ and a row of length $m$, distance
is the minimum of
\[
                       \ell+m-a-z
\]
over increasing partial matchings, where $a$ is the number of
pairs and $z$ the number of equal-letter pairs.
\end{lemma}
\begin{proof}
The pairs of an alignment are strictly increasing in both
indices. The cost is $(\ell-a)+(m-a)+(a-z)$. Conversely,
traverse any such matching by inserting gaps for all skipped
positions. Only equality of letters enters this formula, so
any injective encoding of the symbols gives the same costs.
\end{proof}

\subsection{Scoring assignments}
A map $f\colon\{0,\ldots,m-1\}\to V$ gives a \emph{choice
word} with letter $(i,f(i))$ at each position $i$. Write
$e(f)$ for the number of pairs $0\le i<j<k$ with $f(i)$
adjacent to $f(j)$. The final position permits the shift
for $j=k-1$.

\begin{lemma}\label{lem:reward}
For a choice word $X$,
\[
     P(X)=nm-mb-e(f),\qquad
     |\{i:d(T_i,X)\le m-1\}|=mb+e(f).
\]
Its radius is $m$.
\end{lemma}
\begin{proof}
Measure savings from $m$. A vote for a chosen code saves one
on the diagonal, and no alignment can save more since $X$
contains no filler. Other votes and all neutral rows save zero.

In an edge row any exact match uses a shifted position. A
matching with $m$ pairs would be the identity, so making a
match forfeits at least one pair. By Lemma~\ref{lem:matching}
a positive saving requires both codes to match and is at most
one. If both match, pairing position $h$ with $h+1$ for
$0\le h<m-1$ realizes that saving. For each $0\le i<j<k$,
exactly one edge row saves a unit if the vertices are adjacent,
and none otherwise. Every saving is zero or one, giving both
formulas. The neutral rows give the radius.
\end{proof}

\subsection{Excluding all other words}
The candidate length is free and a candidate can use private
letters repeatedly. We bound the total saving from all its
positions.

\begin{lemma}\label{lem:force}
For a word $X$ of length $\ell$, count a code occurrence as
eligible if $\ell\ne m$ or its position agrees with its code
index. Let $c$ be the number of eligible occurrences. Then
\begin{equation}\label{eq:credits}
       n\max\{\ell,m\}\le P(X)+\ell(E+1)+cb.
\end{equation}
In particular, $P(X)\le nm-mb$ forces $X$ to be a choice word.
\end{lemma}

\begin{proof}
Each position can contribute one match per edge row, one for
the owner of its symbol if it is a filler, and one per vote
for its code if eligible. By Lemma~\ref{lem:matching} the saving
on a row from $\max\{\ell,m\}$ equals
$z-(\min\{\ell,m\}-a)$ for an optimal matching.
The only exact match omitted from the preceding allowances
could be to a vote code in a wrong position at length $m$.
There is at most one such match on that row and it requires
$a<m$, so the pairing deficit covers it. Summing gives
\eqref{eq:credits}.

Suppose $P(X)\le nm-mb$. If $\ell>m$, then $c\le\ell$ and
\eqref{eq:credits} imply
\[
                      (\ell-m)n\le\ell(b+E+1).
\]
But $\ell\le(\ell-m)(m+1)$ and $n>(m+1)(b+E+1)$.
Thus $\ell\le m$ and $mb\le m(E+1)+cb$. Since $b>m(E+1)$,
we obtain $m\le c\le\ell\le m$. Every position carries a code
with its own index.
\end{proof}

\subsection{The decision thresholds}
\begin{proof}[Proof of Theorem~\ref{ext:hard}]
A choice word always exists and attains cost at most $nm-mb$.
By Lemmas~\ref{lem:reward} and~\ref{lem:force} every median is
a choice word of length and radius $m$. The threshold $nm-K$
is met precisely when every pair among the first $k$ chosen
vertices is adjacent. The vertices are then distinct by
looplessness, so they form a $k$-clique. Conversely a clique
gives such an assignment with an arbitrary final vertex. The
same witnesses meet the extra radius bound $m$.

For the exception problem, require at least $K$ rows within
distance $m-1$, or at most $n-K$ failures. A clique suffices
by Lemma~\ref{lem:reward}. Conversely suppose a length-$\ell$
word passes $h\ge K$ tests. Every passed test saves at least
$\max\{\ell,m\}-m+1$ and no other test has negative saving.
Using \eqref{eq:credits} gives
\[
                h(\max\{\ell,m\}-m+1)\le\ell(E+1)+cb .
\]
If $\ell=m+s$ with $s\ge1$, then $h\ge mb$ and $c\le \ell$
give $(m-1)sb\le\ell(E+1)$. This is impossible since
$\ell\le(m+1)s$, $b>m(E+1)$ and $m(m-1)>m+1$ for $m\ge3$.
Therefore $\ell\le m$ and $P(X)\le nm-h\le nm-K$, again
giving a clique.

Clique parameterized by $k$ is $\WH$-complete
\cite[Corollary~3.2]{df}. For excluded trivial inputs decide Clique
directly and apply the construction with $k=2$ to a pair of
adjacent or nonadjacent vertices according to the answer. In
the remaining cases the output parameters are $k+1$ for the
median and $k$ for the radius with exceptions. This proves the
claimed hardness.
\end{proof}

\section{Finding a median on a fixed alphabet}\label{sec:median}

For a center, a single failed row supplied a branching rule.
For a median almost every row may be indifferent to the positions
of the edits. A position mentioned by very few rows can still
change the optimum. We need a way to select the rows among
which a correct position is frequent. The selection will use
only distances to auxiliary words that are independent of the
positions still to be found.

\subsection{Which segments can contain an edit?}
Use $r=2D_0$ as in Theorem~\ref{ext:median}. If $r=0$ return
the common input. Otherwise take $W=T_1$ and use the partition
and scales of \eqref{eq:scales}. Fix a shortest script $z_i$
from $W$ to each row $T_i$. Fix, for the proof only, a median
$X$ over $\Sigma$ and a shortest script $s$ from $W$ to $X$.
Such an $X$ minimizes the sum even over words with additional
letters. Indeed the unrestricted minimum exists by well ordering,
and a letter map fixing $\Sigma$ projects a minimizer into
$\Sigma$ without increasing its cost. We have
$\#z_i=d(W,T_i)\le D_0\le r$. By \eqref{eq:diam},
$\#s\le r$ and $d(X,T_i)\le r$ for every $i$.

A row mentions every segment index within $J_0=4Gr+2G$
of the segment of some event in its script. Call an index
\emph{eligible} if at least half the rows mention it.

\begin{lemma}\label{lem:eligible}
There are at most $M=2r(2J_0+1)$ eligible indices. Every event
of $s$ lies in an eligible segment.
\end{lemma}
\begin{proof}
Count incidences between rows and indices. Each row mentions at
most $r(2J_0+1)$ indices, giving the bound. More generally, if
each row in a nonempty list mentions at most $h$ objects, at
most $bh$ objects are mentioned by a fraction at least $1/b$,
for $b>0$.

Take an event of $s$ and its maximal group under successive
segment gaps at most $4G$. Its $g\ge1$ events span at most
$4Gr$ segments in index difference. If a row does not mention
the chosen event's segment, the group's span and its $G$
exterior segments on each side are free of row events. Deleting
the group saves at least $g$ on that row by Lemma~\ref{lem:erase}.
On any other row the cost increases by at most $g$, by
Lemma~\ref{lem:script} and the triangle inequality. If fewer
than half the rows mentioned the index, deleting the group
would improve the sum.
\end{proof}

\subsection{Describing a median without locating every edit}
Put
\[
                 L_0=6Hr+4H+2D+r,\qquad L_1=3H+6Hr.
\]
A \emph{template} is an ordered list of at most $r$ replacements,
called slots. Each consumes a specified number of anchor letters
between zero and $L_0$ and writes a specified word of length at
most $L_0$ over $\Sigma$. A fixed slot specifies a starting
coordinate within $L_1$ of an endpoint of an eligible segment.
A movable slot specifies just an eligible segment.

A placement gives starting coordinates in order. Each slot must
fit in the anchor and finish no later than the next start. A fixed
slot must use its stated position. A movable slot must lie within
its segment, with both endpoints on period boundaries, and the
segment must contain a full period of length $p\le D$ with
$p>0$. Copy all intervening anchor letters. We can require a
set $J$ of starts, each a pair of a slot tag and a coordinate.
Tags distinguish occurrences even when the written words are
equal. We number slots by the number of slots following them.

\begin{lemma}\label{lem:templates}
Writing $a=|\Sigma|$, the number of templates is at most
\begin{equation}\label{eq:templates}
       P_0=\bigl(1+M(1+2(2L_1+1))(L_0+1)(a+1)^{L_0}\bigr)^r .
\end{equation}
For given prescribed starts, choosing each start as early as
possible finds a placement whenever one exists.
\end{lemma}
\begin{proof}
Each eligible index gives one movable label and at most
$2(2L_1+1)$ fixed labels. Choose a consumed length and a word
to write. Padding with a spare marker bounds the number of
words by $(a+1)^{L_0}$ and gives the same list bound for the
sequence of slots. Extraneous choices can be discarded.
At any step, replacing the start in a feasible placement by
an earlier allowed one leaves all later choices available.
Induction proves the greedy rule. Each step tests at most
$|W|+1$ starts.
\end{proof}

\begin{lemma}\label{lem:cover}
Some enumerated template has a placement producing $X$ in which
every movable slot is the box of Lemma~\ref{lem:box} for its
events, with unchanged margins. Thus the comparison cuts of
that lemma are available whenever the row script avoids the
enlarged box.
\end{lemma}
\begin{proof}
Partition $s$ by joining successive events at coordinate gaps
at most $6H$. Each block spans at most $6Hr$ letters. If one
event is within $3H$ of an endpoint of its segment, encode every
event of the block by a separate fixed slot. All these coordinates
are within $L_1$ of that endpoint, which belongs to an eligible
segment by Lemma~\ref{lem:eligible}. The number of letters consumed
is the read bit and the word written is the optional emission.

Otherwise all events of the block lie in one segment, since a
step across a boundary would exceed $6H$. The segment has a short
period. Round the extreme coordinates outward with the $2H$
margins used in the proof of Proposition~\ref{prop:transfer}.
Make this box one movable slot. It consumes at most
$6Hr+4H+2D$ letters. Its written word is the output of the
script on the box, at most $r$ letters longer. The extensions
of a box beyond its block are each shorter than $3H$, so
the gaps between blocks ensure the placements are ordered
and disjoint. There are at most as many slots as events.
Copying the gaps gives $X$ with the claimed occurrences.
\end{proof}

\subsection{Common comparison words}
Fix a template and a feasible set $J$ of prescribed starts.
A movable slot with no prescribed start is \emph{free}.
Index the free slots by $j$. Let $A_j$ be the word written
and $U_j$ the first period word of its segment, of length $p_j$.
For an exponent vector $c$ replace every free output $A_j$
by $U_j^{c_j}$, leaving the other outputs unchanged.
Write $Z_c$ for the resulting word.

\begin{lemma}\label{lem:canonical}
The word $Z_c$ is the same for every placement respecting $J$.
With
\[
 E=L_0+r,\qquad 0\le c_j\le E,\qquad
 g_j(u)=d(A_j,U_j^u),\qquad \Gamma(c)=\sum_j g_j(c_j),
\]
every such placement word $Y$ satisfies
\begin{equation}\label{eq:layout}
 d(Y,Z_c)\le\Gamma(c)\le C:=rDE,\qquad
 d(Z_c,Z_e)\le \rho(c,e):=\sum_j p_j|c_j-e_j|.
\end{equation}
\end{lemma}
\begin{proof}
Induct on the remaining slots from any common anchor coordinate.
With none left, both placements copy the suffix. If the next
starts agree, apply induction after the slot. Otherwise the slot
is free. Write $x<y$ for its starts and $b$ for its width.
All starts following the slot at $y$ are legal after $x+b$.
By induction from $x+b$ we may use these same later starts
after the slot at $x$. Since all endpoints are period boundaries,
\[
                W[x+b,y+b)=W[x,y)=U_j^{(y-x)/p_j}.
\]
Moving the slot from $x$ to $y$ exchanges this power with
$U_j^{c_j}$, leaving $Z_c$ unchanged.

For the inequalities concatenate comparisons on the individual
pieces. Powers of one word have distance their length difference.
Each $g_j(c_j)$ is at most $DE$ by Lemma~\ref{lem:distance} and
there are at most $r$ slots.
\end{proof}

For each row $T$ compute
\begin{equation}\label{eq:upper}
                     B_T=\min_c\{d(T,Z_c)+\Gamma(c)\}
\end{equation}
over the integer vectors just specified. Every placement $Y$
has $d(T,Y)\le B_T$ by \eqref{eq:layout}. For no free slots
there is a single empty vector.

A row \emph{mentions a start} if its script has an event within
$L_0+D$ of that coordinate, for any of the $r$ possible tags.
Thus a row mentions at most
\begin{equation}\label{eq:hits}
                          L=r^2(2(L_0+D)+1)
\end{equation}
starts. Use the particular template and placement in
Lemma~\ref{lem:cover} and let $F$ be the set of its starts.

\begin{lemma}\label{lem:clean}
If $J\subseteq F$ and $T$ mentions no member of
$F\setminus J$, then $d(T,X)=B_T$.
\end{lemma}
\begin{proof}
Every free box of that placement, enlarged by $D$ on each
side, contains no row event. Use one optimal comparison of
$X$ to $T$ for all the boxes. In box $j$ Lemma~\ref{lem:box}
gives
\[
         A_j=U_j^{h_j}F_j U_j^{k_j},\qquad
         F_j\ \text{compared with}\ U_j^{v_j}.
\]
The cuts are at the designated occurrences in $X$ and are
ordered in the comparison. If this part costs $n_j$, put
$c_j=h_j+v_j+k_j$. Then $g_j(c_j)\le n_j$ by adjoining
the same flanks, and
$c_j\le p_j c_j\le |A_j|+n_j\le E$.

Replace all the $F_j$ by their compared powers. The untouched
pieces of the comparison, including any initial and final
insertions, together with exact matches on the powers, compare
$Z_c$ to $T$ at cost at most $d(T,X)-\sum_j n_j$.
Consequently $d(T,Z_c)+\Gamma(c)\le d(T,X)$, giving the reverse
inequality to the general upper bound.
\end{proof}

\subsection{Rounding the number of periods}
We cannot tell from \eqref{eq:upper} alone which rows have
$d(T,X)<B_T$. Instead we will take a weighted average of the
distances to the words $Z_e$. We need the average to be at most
$B_T$, with equality only when every placement has the same
cost on that row. The equality case is the reason for the
following choice of weights.

\begin{lemma}\label{lem:round}
Let $p,\ell,E$ be integers with $p\ge1$, $E\ge0$ and
$0\le\ell\le pE$. Suppose $g$ on
$\{0,\ldots,E\}$ takes nonnegative integer values, with
$g(0)=\ell$ and $g(c)\ge|pc-\ell|$. There are nonnegative
integer weights $w(e)$ of mass $m=\sum_e w(e)$ with
$0<m\le 2p^2(E+1)^2$ satisfying
\begin{equation}\label{eq:round}
                  \sum_e w(e)p|e-c|\le m g(c)
                   \qquad(0\le c\le E).
\end{equation}
At equality there is some $e$ of positive weight with
$p|e-c|=g(c)+g(e)$.
\end{lemma}

\begin{proof}
First put mass $p$ on the integers adjacent to $\ell/p$,
with this mean. If $\ell=pu+h$, $0\le h<p$, give $p-h$
units to $u$ and, when $h>0$, give $h$ units to $u+1$.
For each integer $c$ the weighted sum on the left is exactly
$p|pc-\ell|$ because $p|e-c|$ is affine between successive
integers as a function of $e$.

Call $c$ tight if $g(c)=|pc-\ell|$. We construct auxiliary
weights for the tight indices. Let $a$ be the largest tight
index with $pa\le\ell$, which exists since zero is tight.
If possible, let $b$ be the least tight index with $pb\ge\ell$.
\begin{itemize}
\item If $pa=\ell$, put one unit at $a$. For every tight
$c$ the equality assertion holds with $e=a$.
\item If $pa<\ell$ and $b$ does not exist, put one unit at
$a$. Then $p(a-c)<g(c)$ for every tight $c$.
\item Otherwise put $pb-\ell$ units at $a$ and $\ell-pa$
at $b$. These are positive, with mass $p(b-a)$ and mean
$\ell/p$. Each tight $c$ is at most $a$ or at least $b$.
Its mean cost is $|pc-\ell|$. The endpoint on the other
side of $\ell/p$ gives $p|e-c|=g(c)+g(e)$.
\end{itemize}
The auxiliary mass lies between one and $p(E+1)$.

Take $p(E+1)^2$ copies of the first weights and add the
auxiliary weights. The total mass is at most $2p^2(E+1)^2$.
At a nontight index, integrality gives slack at least
$p^2(E+1)^2$ in the first part, while the auxiliary cost
is at most $p(E+1)pE$, strictly smaller. At a tight index,
equality requires equality for the auxiliary weights. In that
case they supply the asserted $e$.
\end{proof}

For example take $U=ab$ and $A=ba$. Rounding $|A|/|U|$
alone puts all mass at exponent one. For $c=0$ this gives
equality in \eqref{eq:round}, yet $d(A,U)=2$ and exponent one
cannot certify that equality in the sense of the lemma. Exponent
two can, since $ba\subw abab$. The auxiliary weights supply it.

\begin{lemma}\label{lem:joint}
For the free slots there are nonnegative integer weights $w(e)$
on the exponent vectors, of mass
\[
                       0<m\le Q:=\bigl(2D^2(E+1)^2\bigr)^r,
\]
such that $\sum_e w(e)\rho(c,e)\le m\Gamma(c)$ for every $c$.
At equality some $e$ of positive weight satisfies
$\rho(c,e)=\Gamma(c)+\Gamma(e)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:round} with $p=p_j$, $\ell=|A_j|$ and
$g=g_j$, using the length bound on distance. Take the product
of the coordinate weights. The masses multiply. The contribution
of a coordinate is its own weighted sum times the product of
the other masses. Add the inequalities. Equality requires
equality in every coordinate since all masses are positive.
Choosing the indicated endpoint in each gives the result.
For the empty vector take mass one.
\end{proof}

\subsection{Which rows can distinguish placements?}
Define $M_T=\sum_e w(e)d(T,Z_e)$. We can compute $M_T$
and $B_T$ using the greedy placement alone.

\begin{lemma}\label{lem:ties}
For every row $T$ one has $M_T\le mB_T$. If equality holds,
then $d(T,Y)=B_T$ for every placement word $Y$ respecting $J$.
\end{lemma}
\begin{proof}
Choose $c$ minimizing \eqref{eq:upper}. By \eqref{eq:layout}
and Lemma~\ref{lem:joint},
\[
 M_T\le\sum_e w(e)\bigl(d(T,Z_c)+\rho(c,e)\bigr)
     \le m\bigl(d(T,Z_c)+\Gamma(c)\bigr)=mB_T.
\]
Equality forces the first bound to be tight at every $e$ of
positive weight. Choose $e$ from the equality case of
Lemma~\ref{lem:joint}. Then
\[
                 d(T,Z_e)=B_T+\Gamma(e).
\]
Since $d(Y,Z_e)\le\Gamma(e)$, the triangle inequality gives
$d(T,Y)\ge B_T$. The opposite inequality always holds.
\end{proof}

Call a row \emph{strict} when $M_T<mB_T$, and let $\mathcal S$
be the list of strict rows, retaining their multiplicities.

\begin{lemma}\label{lem:pivot}
For the template of $X$ and $J\subseteq F$, either $\mathcal S$
is empty and every placement respecting $J$ is optimal, or some
start in $F\setminus J$ is mentioned by at least
$|\mathcal S|/(2CQr)$ strict rows.
\end{lemma}

\begin{proof}
If there are no strict rows, apply Lemma~\ref{lem:ties} to
$X$ and to any other placement. Otherwise the integer gaps
$mB_T-M_T$ are at least one on $\mathcal S$ and zero elsewhere.
Optimality of $X$ gives $P(X)\le P(Z_e)$ for every $e$. Multiply
by $w(e)$, sum, and use Lemma~\ref{lem:ties} outside $\mathcal S$.
It follows that
\[
 |\mathcal S|
 \le\sum_{T\in\mathcal S}(mB_T-M_T)
 \le m\sum_{T\in\mathcal S}\bigl(B_T-d(T,X)\bigr).
\]
Each difference on the right is at most $2C$, since
$d(T,Z_c)\le d(T,X)+\Gamma(c)$ for every $c$. By
Lemma~\ref{lem:clean} a positive difference requires a mention
of some start in $F\setminus J$. There are at most $r$ such
starts and $m\le Q$. Counting mentions proves the assertion.
\end{proof}

\begin{example}
Return to the words $W=(ab)^u$ and $V=(ab)^{u-1}$ from the
introduction. Take $k$ copies of each and one word $R$ obtained
by deleting an interior $a$ of $W$. For every $Y$,
\[
                      P(Y)\ge 2k+d(Y,R).
\]
Equality holds at $R$, the unique median. We can take all scripts
to $V$ to delete the initial $ab$. For sufficiently large $u$
and a deletion near the middle, the only row mentioning the start
of the box around the missing $a$ is $R$.

For this single free slot, write the box width as $2h$. Its
output $A$ satisfies $(ab)^{h-1}\subw A\subw(ab)^h$.
Thus $g(c)=|2c-(2h-1)|$ for all $c$. The weights of
Lemma~\ref{lem:round} split equally between $h-1$ and $h$,
giving the words $V$ and $W$. The mean distance to these words
is one for every row. We have $B_V=B_W=1$ and $B_R=2$, since
$Z_c$ always has even length and $g(c)\ge1$. The strict rows
therefore consist of $R$ alone, however large $k$ is.
\end{example}

\subsection{Completing the search}
\begin{proof}[Proof of Theorem~\ref{ext:median}]
Enumerate the templates of Lemma~\ref{lem:templates}. For each
one start with $J=\varnothing$. At a node discard an infeasible
placement problem. Otherwise record the greedy placement word
and its entire score $P$. Compute $\mathcal S$ as above. If
it is empty or depth $r$ has been reached, stop this branch.
Otherwise make a child prescribing each start mentioned by at
least $|\mathcal S|/(2CQr)$ strict rows, one new start per child.
Return a recorded word of least score.

On the template in Lemma~\ref{lem:cover}, any $J\subseteq F$
admits the placement of $X$. By Lemma~\ref{lem:pivot} the search
either records a median at this node or has a child that extends
$J$ within $F$. Since $|F|\le r$, some recorded word is optimal.

By \eqref{eq:hits} and the incidence bound of
Lemma~\ref{lem:eligible}, there are at most $2CQrL$ children
per node. Thus at most
\begin{equation}\label{eq:mednodes}
                         P_0(1+2CQrL)^r
\end{equation}
nodes suffice. The lengths $L_0,L_1,E$ are $O((r+1)^3)$,
and $D,H,G,M,C,L$ are polynomial in $r$. Formula
\eqref{eq:templates} contributes a factor
$(2+r+a)^{O((r+1)^4)}$, and $Q=(2+r)^{O(r)}$. The choices of
words $Z_c$ number at most $(E+1)^r$ per node. Their lengths
are at most $|W|+r(L_0+DE)$, and the weights have
$O(1+r\log(r+2))$ bits. The greedy placement, the integer
computations of the weights and counts, and all prefix-distance
tables therefore fit within the asserted time.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
An alignment may leave many positions for one edit. A row
rejecting a trial resolves some of that ambiguity if the trial
shares its profile with a shortest script to a solution. The
row itself can name the letters whose identities matter to it,
keeping the branching bound independent of the alphabet.

For a median we have to trade gains on one row against losses on
others. The construction in Section~\ref{sec:hard} makes the gain
from a pair of matches depend on a graph edge. Its alphabet grows
with the graph. On a fixed alphabet we can specify each
short replacement before choosing its position. Lemma~\ref{lem:pivot} requires
global optimality because its auxiliary words may violate a
prescribed radius.

Even a binary sublist may need exponentially many tests in $r$.
This gives no lower bound on decision time. Conversely, the
upper bound on sublist size leaves word lengths unrestricted.

\subsection{Open questions and promising directions}
Can every intersection of edit balls of radius $r$ be defined
by $2^{O(r)}$ of those balls? The Hamming bound and the separated
binary blocks suggest looking first at equal radii. The proof of
Proposition~\ref{prop:sample} pays separately for the profile of
a row and for avoiding a query. A bound on the number of rows
that can each be uniquely rejected by some word might avoid
counting all possible gaps in every profile.

Can one find, on a fixed alphabet, a word minimizing the sum
among all centers of radius at most $r$ in fixed-parameter time
in $r$? Theorem~\ref{ext:sample} lets us retain a bounded list
for feasibility. A possible approach is to treat the rows on
this list individually and use the averaging argument only for
the remaining rows. The difficulty is to keep the comparison
words feasible while moving edits that affect the sum.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools developed the
arguments, wrote the paper and software, and formalized the
proofs. Separate AI reviews examined the prior work, mathematical
arguments, formal statements and exposition. No human verification
of the mathematics is claimed.

\subsection{Lean formalization}
The formalization \cite{lean} takes minimum alignment cost on
lists of natural numbers as the distance. It proves the script
description, the periodic and nonperiodic alignment arguments,
Proposition~\ref{prop:transfer} and correctness of the center
search for individual budgets, a predicate on length and any
anchor set of size greater than $t$. It proves the insertion
and deletion tests, the direct insertion search and its node
bound, the sublist and binary obstruction bounds, and the
equivalences with Clique on the constructed words, including the
description of all their medians.

For the median algorithm Lean proves that the finite candidate
set stays in the alphabet and contains a global minimizer. It
includes the template construction, the common comparison words,
the weights and the selection of starts. Lean indexes exponent
vectors by all slots. At a slot that is not free, an auxiliary
exponent $c$ inserts $c$ zeros before the fixed output and adds
$c$ to the penalty. Removing them changes distance by at most
$c$, so one may take this exponent zero in \eqref{eq:upper}.
The product weights put all their mass there in this coordinate.
Auxiliary words may use additional symbols, as allowed by the
projection argument in Section~\ref{sec:median}.

The formal searches count distinct visited states per anchor
and profile or per template. They can include redundant branches,
with an empty candidate on failed placements. Lean uses choice
for shortest scripts, legal trials, selections of failed rows
and weights satisfying the proved bounds. The paper gives
deterministic procedures for these choices and analyzes the cost
of computing them, the sublist and the reduction. The running
times and the use of $\WH$-completeness of Clique are outside
Lean. Finite tests play no role in the proofs.

\end{document}